\documentclass[11pt,a4paper,twoside]{article}
\usepackage[width=153mm,top=28mm,bottom=28mm,headheight=15pt,headsep=7.5mm,footskip=12mm,centering]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,needspace,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Strong locality of simple unitary vertex operator algebras},pdfauthor={Bodi Shaibat},
 pdfsubject={Mathematical physics. Proposed proof.},
 pdfkeywords={vertex operator algebras, conformal nets, locality, energy bounds}}
\allowdisplaybreaks[1]
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pub}[2]{\href{https://doi.org/#1}{#2}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.7ex minus -.2ex}{1.35ex plus .25ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0pt}{1.75em}{#1}{#2}}
\renewcommand{\tableofcontents}{\par\medskip\centerline{\normalsize\bfseries Contents}\smallskip\begingroup\small\@starttoc{toc}\endgroup}
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep\bfseries #1\ #2.]\normalfont\ignorespaces}
\def\@opargbegintheorem#1#2#3{\trivlist\item[\hskip\labelsep\bfseries #1\ #2\ \normalfont(#3).]\normalfont\ignorespaces}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\head}[1]{\par\addvspace{.6\baselineskip}\Needspace{3\baselineskip}\noindent\textit{#1}\enspace\ignorespaces}
\newcommand{\qedsymbol}{\ensuremath{\square}}
\newcommand{\qed}{\unskip\nobreak\hfill\penalty50\hskip.4em\hbox{\qedsymbol}}
\newenvironment{proof}[1][Proof]{\par\addvspace{.48\baselineskip}\Needspace{2.9\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}{\ifhmode\qed\else\nobreak\noindent\hfill\qedsymbol\fi\par\addvspace{.55\baselineskip}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\rightmargin}{1.6em}\setlength{\parsep}{0pt}}\item\relax\small\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}

\hypersetup{bookmarksdepth=2}
\newcommand{\hd}[1]{\Needspace{6\baselineskip}\section{#1}}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Strong locality of simple unitary vertex operator algebras}{opening}
\begin{center}
{\LARGE\bfseries Strong locality of simple unitary\\[3pt]vertex operator algebras\par}
\vspace{12pt}
{\large Bodi Shaibat\par}
\vspace{5pt}
{\small\itshape Preprint, version 1.1\quad $\cdot$\quad 18 December 2026\par}
\end{center}
\begin{abstract}
We propose a proof that every simple unitary vertex operator algebra satisfies polynomial energy bounds and is strongly local. The argument concerns the vacuum representation and assumes neither strong rationality nor finite generation. It separates two analytic questions. First, given polynomial energy bounds, we show how commutation of smeared fields on smooth vectors leads to commutation of the von Neumann algebras generated by their closures. We use a time average of positive quadratic forms whose inverse preserves the smooth domain. Second, we derive the energy bounds from a positive expansion of a four-point function. On each finite energy band we choose a pair of inputs that maximizes a radially translated product. A weighted Virasoro inequality bounds the mean grade in the crossed expansion for these inputs. Consequently a fixed finite set of grades accounts for at least half the squared norm, independently of the band. A commutator estimate then improves the bound on each of the corresponding fields and closes the argument at the original energy cutoff.
\end{abstract}
\tableofcontents

\hd{The locality question}\label{intro}
Two fields smeared in disjoint intervals commute on smooth vectors when
their mode sums satisfy suitable estimates. Does that commutation persist
for the bounded operators generated by their closures? A separate question
arises even earlier. Why should a unitary algebraic theory supply those
estimates for every field?

\Needspace{7\baselineskip}
\pdfbookmark[2]{Theorem 1. Strong locality}{main}
\begin{theorem}[CKLW Conjecture 8.18]\label{main}
Every simple unitary vertex operator algebra in the sense of Carpi,
Kawahigashi, Longo and Weiner~\cite{cklw5} satisfies polynomial energy
bounds and is strongly local. Its local von Neumann algebras give an
irreducible conformal net.
\end{theorem}

\head{Plan of the proof.}
Sections~\ref{sec:locality5} and~\ref{sec:chiral5} treat the passage
to bounded operators assuming energy bounds. The remaining sections
derive these bounds on the vacuum space. We track the cutoff in the
last step because an estimate involving the unknown norm on a larger
band would leave the argument open.

\vfill
\noindent\begin{minipage}{\linewidth}\footnotesize
\emph{2020 Mathematics Subject Classification.} Primary 17B69. Secondary 81T40, 46L60.\par
\smallskip
\emph{Preparation and status.} Bodi Shaibat directed the research. OpenAI Codex developed
the mathematical arguments and drafted the source material. ChatGPT selected the vacuum arguments, edited the exposition and prepared the typesetting. The proposed proof awaits independent specialist review.
\end{minipage}
\par\newpage

\head{Relation to earlier work.}
Carpi, Tanimoto and Weiner~\cite[Thm.~3.7]{ctw5} deduce strong locality from suitable generators, including Hermitian primary fields with optimal global or corresponding local energy bounds. Carpi and Tomassini~\cite[Thm.~4.5]{ct5} obtain polynomial bounds for certain finite extensions starting from exponential energy bounds. In the strongly rational case the argument of OpenAI~\cite[Sec.~3]{oai5} uses a finite generating filtration and a convergent graded trace. Its first iteration compares norms at cutoffs $N$ and $N+c_0$ for a fixed $c_0$.

The descent from a commutator to a mode bound in Section~\ref{sec:complete5} follows Carpi, Tanimoto and Weiner and the argument in the strongly rational case. The new input proposed here is a bound on the grades needed to control a four-point maximum, uniform in $N$ (Proposition~\ref{arg25}). It permits a comparison at $N$ itself. For the separate passage to strong commutation, Proposition~\ref{arg9} uses a time interval of commutation and allows arbitrary polynomial energy orders. Henriques and Tener~\cite[Thms.~5.10 and 5.11]{ht5} obtain energy bounds from integrability and identify it with AQFT-locality. They state the general locality question in their introduction.

\hd{Commutation on a smooth domain}
\label{sec:locality5}

The issue here does not require conformal symmetry or even a spectral gap. A positive time average of squares is useful if its inverse preserves all smooth energy domains. The key estimate is on a compressed inverse, where relative bounds on derivatives of a compactly supported averaging weight may grow with the energy cutoff. Logarithmic growth at each fixed derivative order is harmless.

\subsection{Setting}
Let $H$ be self-adjoint and $K=1+|H|$, $\mathcal D=\bigcap_{j\ge0}\operatorname{Dom}K^j$ with its graph seminorms $\|v\|_j=\|K^j v\|$. For any operator $F$ in the argument, assume that $F,F^+:\mathcal D\to\mathcal D$ are continuous linear maps and formal adjoints on $\mathcal D$. The scalar product is linear in its second variable. In particular they are closable on $\mathcal D$. The continuity can equivalently be stated as a finite loss of powers for each requested output seminorm, without a uniform bound on the losses. If both operators already map $\mathcal D$ to itself, the formal adjoint relation gives this continuity by the closed graph theorem on the Fr\'echet space. Write $F_t=e^{itH}Fe^{-itH}$ there. The orbit is smooth on each vector for this topology, including all iterated commutators with $H$. Write $\mathcal W(F)$ for the von Neumann algebra generated by the closure of $F|_{\mathcal D}$, equivalently the smallest algebra to which the closure is affiliated. Its commutant consists of bounded operators $B$ for which $B\oplus B$ and $B^*\oplus B^*$ preserve the closed graph. This is the graph projection characterization of affiliation.

\Needspace{9\baselineskip}\pdfbookmark[2]{Regularity of a local inverse}{proof7}
\begin{lemma}[regularity of a local inverse]\label{arg7}
For any finite list $T_a$ as above and $b>0$, put
\begin{equation}
 g(t)=
 \begin{cases}
 \exp[-1/(1-t^2/b^2)],& |t|<b,\\
 0,& |t|\ge b,
 \end{cases}\qquad
 Q=1+\sum_a\int g(t)(T_a^+)_t(T_a)_t\,dt
 \quad\text{on }\mathcal D .
 \label{eq:gram5}
\end{equation}
$Q$ maps $\mathcal D$ bijectively onto itself, its closure is self-adjoint and its bounded inverse $R=\overline Q^{-1}$ maps $\mathcal D$ continuously onto $\mathcal D$.
\end{lemma}
\begin{proof}
The integral is a vector integral on the smooth domain, continuous there since the time group preserves all the norms. $Q$ is symmetric and $Q\ge1$. For $N\ge2$ let $P_N=\mathbf1_{[1,N]}(K)$ and $Q_N=P_N Q P_N$ on $P_N\mathcal H$. This is a bounded operator on that space, even if the space has infinite dimension. It is at least the identity there. For $j\ge1$,
\begin{equation}
 \big\| Q_N^{-1/2}\operatorname{ad}_{H}^j(Q_N)
                     Q_N^{-1/2}\big\|
           \le C_j(1+\log N)^{2j}.
 \label{eq:rel5}
\end{equation}
Indeed $P_N$ commutes with time. On the smooth domain, conjugating $Q$ translates the weight to $g(t-s)$, and differentiating $j$ times at $s=0$ replaces $g$ by $(-1)^j g^{(j)}$ in $i^j\operatorname{ad}_H^j Q$. These identities compress without any intermediate energy projection inside the square. Thus the relevant compressed quadratic form in absolute value is bounded by
\[
        \sum_a\int |g^{(j)}(t)|\,\|(T_a)_t u\|^2\,dt ,
          \qquad u\in P_N\mathcal H .
\]
Put $x=(1-t^2/b^2)^{-1}$. Differentiation, using $x'=2tx^2/b^2$, gives $|g^{(j)}|\le C_j g x^{2j}$ inside the support. Choose $m$ with $\|T_a u\|\le C\|K^m u\|$ for all the finitely many $a$. Where $x\le(4m+4)\log N$ the comparison follows immediately. On the remaining interval $e^{-x}x^{2j}\le C_j e^{-x/2}\le C_j N^{-2m-2}$, while $\|(T_a)_t u\|\le C N^m\|u\|$. The extra term is bounded by a constant times $\|u\|^2$. The desired operator norm follows by self-adjointness after the phase $i^j$ and $Q_N\ge1$.

Take $f\in\mathcal D$ and $u_N=Q_N^{-1}P_N f$. The following estimates are on $P_N\mathcal H$, so that powers of $H$ occurring in the commutators there are bounded:
\begin{equation}
 \|Q_N^{1/2}H^k u_N\|
       \le C_k(1+\log N)^{2k}\|K^k f\|,\qquad k\ge0 .
 \label{eq:gal5}
\end{equation}
At $k=0$ use $\|Q_N^{-1/2}\|\le1$. Apply $H^k$ to the equation and multiply by $Q_N^{-1/2}$. Commuting all $H$'s to the right gives, for the left side, the upper bound
\[
 \|H^k P_N f\|+
 \sum_{j=1}^k \binom{k}{j} C_j(1+\log N)^{2j}
             \|Q_N^{1/2}H^{k-j}u_N\|.
\]
Induction gives \eqref{eq:gal5}. It also bounds $\|K^k u_N\|$ with the same log power and an enlarged constant, since $\||H|^j u_N\|=\|H^j u_N\|$.

The uncompressed residual $w_N=f-Q u_N$ has $P_N w_N=0$. For every integer $l\ge1$, continuity of $Q$ on $\mathcal D$ gives some $m_l\ge l$ such that
\begin{equation}
 \|w_N\|\le N^{-l}\big(\|K^l f\|+C_l\|K^{m_l}u_N\|\big)
      \le C'_l N^{-l}(1+\log N)^{2m_l}\|K^{m_l}f\| .
 \label{eq:res5}
\end{equation}
No uniform bound on $m_l$ as $l$ increases is needed. By positivity $\|v\|\le\|Qv\|$ on $\mathcal D$, and $u_{2N}-u_N$ has spectral support through $2N$. Hence
\[
       \|K^k(u_{2N}-u_N)\|
          \le (2N)^k(\|w_{2N}\|+\|w_N\|).
\]
For any fixed $k$, take $l=k+2$ and sum on dyadic $N$. This proves convergence in every graph norm to one $u\in\mathcal D$, continuously in $f$. By continuity and \eqref{eq:res5}, $Qu=f$. The solution is unique. The closure of $Q$ is symmetric, bounded below by one and surjective since its range is closed and contains the dense $\mathcal D$. Its inverse is bounded everywhere and symmetric, hence self-adjoint. This proves the assertion.\end{proof}

\Needspace{13\baselineskip}\subsection{Bounded columns}
\Needspace{9\baselineskip}\pdfbookmark[2]{A bounded description of the entire graph}{proof8}
\begin{lemma}[a bounded description of the entire graph]\label{arg8}
In Lemma~\ref{arg7} take $T_1=F$ and $T_2=i[H,F]$. There exists a bounded $A$ extending $FR$ on $\mathcal D$. Both $A$ and $A^*$ preserve $\mathcal D$ and
\begin{equation}
     \operatorname{Graph}(\overline{F|_{\mathcal D}})
          =\overline{\{(Rv,Av):v\in\mathcal H\}} .
          \label{eq:column5}
\end{equation}
In particular $\mathcal W(F)\subset W^*(R,A)$.
\end{lemma}
\begin{proof}
For $u\in\mathcal D$ the Hilbert-valued function $F_t u$ has derivative $(T_2)_t u$. Evaluation at zero is bounded by the one-dimensional first Sobolev norm on $[-b/2,b/2]$ by integrating the fundamental theorem of calculus and using Cauchy--Schwarz. The weight has positive minimum there. Hence
\[
         \|Fu\|^2\le C_b\langle u,Qu\rangle,\qquad
         \|FRv\|^2\le C_b\langle Rv,v\rangle\le C_b\|v\|^2
           \quad(v\in\mathcal D).
\]
The formal adjoint of $i[H,F]$ is $i[H,F^+]$. Lemma~\ref{arg7} gives $R\mathcal D=\mathcal D$. The extension $A$ satisfies $A^*|_{\mathcal D}=R F^+$ there. The graph on $\mathcal D$ is exactly the column $(R,A)$ on $\mathcal D$. Continuity of that bounded column and density give \eqref{eq:column5}. The closed range span reduces the diagonal action of the common commutant of $R,A$ by the same identity. This is the required affiliation. We have used no assertion about the maximal adjoint domain of $F$.\end{proof}

\Needspace{13\baselineskip}\subsection{Strong commutation}
\Needspace{9\baselineskip}\pdfbookmark[2]{Locality on a time interval}{proof9}
\begin{proposition}[locality on a time interval]\label{arg9}
Let $F,G$ satisfy the smooth-domain assumptions above. Suppose that on $\mathcal D$
\begin{equation}
            [F_t,G]=[F_t^+,G]=0,\qquad |t|<b_0
            \label{eq:buffer5}
\end{equation}
for some $b_0>0$. Then $\mathcal W(F)$ and $\mathcal W(G)$ commute. Equivalently the closures from $\mathcal D$ commute strongly in the sense of commuting generated von Neumann algebras.
\end{proposition}
\begin{proof}
Use $0<b<b_0$ in Lemma~\ref{arg8}. Differentiate \eqref{eq:buffer5} on the smooth domain, where $G$ acts continuously. All four factors $(T_a)_t,(T_a^+)_t$ therefore commute there with $G$ throughout the integration interval. Thus $QG=GQ$ on $\mathcal D$. Since $Q$ is a bijection of this very domain, $RG=GR$ there. It follows that $A=FR$ and $A^*|_{\mathcal D}=RF^+$ also commute with $G$ there. Each of $R,A,A^*$ preserves $\mathcal D$. The diagonal action of each preserves the graph of $G$ on this domain, hence its closure by boundedness. Thus $R,A$ belong to $\mathcal W(G)'$. Now use \eqref{eq:column5}.\end{proof}

The open interval permits differentiating the commutator before forming the positive square. Compressing each factor separately, commuting a sharp spectral projection with a field, or taking a resolvent of $1+F^+F$ without the time average would lose the argument. No essential self-adjointness of a symmetric $F$ is asserted or needed. The theorem concerns the designated graph closures. Arbitrary extensions may have different commutants.

\hd{Strong locality for energy-bounded chiral fields}
\label{sec:chiral5}

Use the conventions of Carpi, Kawahigashi, Longo and Weiner (CKLW) \cite{cklw5}. A unitary vertex operator algebra (VOA) has a Hilbert completion and conformal Hamiltonian $L_0$. For a homogeneous $a$ of weight $d_a$ write
\[
  Y(a,z)=\sum_{j\in\mathbb Z} a_{(j)}z^{-j-1}
        =\sum_{m\in\mathbb Z} a[m]z^{-m-d_a},\qquad
  a[m]=a_{(m+d_a-1)} .
\]
Then $[L_0,a[m]]=-m a[m]$. The smeared field for a smooth circle test $f$ uses the second indices, $\sum_m\widehat f_m a[m]$, with the Fourier convention chosen correspondingly. Multiplication by the appropriate circle monomial converts the two conventions and preserves test supports. By polynomial energy bounds we mean that for each such $a$ there are powers $r,k$ and a constant $C$ such that
\begin{equation}
       \|a[m]\xi\|\le C(1+|m|)^r\|(1+L_0)^k\xi\|,
       \qquad \xi\in V,\quad m\in\mathbb Z .
       \label{eq:energyvoa5}
\end{equation}
Here $V$ is the algebraic direct sum of the energy spaces.

\Needspace{9\baselineskip}\pdfbookmark[2]{Locality under energy bounds}{proof13}
\begin{proposition}[locality under energy bounds]\label{arg13}
A simple unitary VOA satisfying \eqref{eq:energyvoa5} for every homogeneous field is strongly local in CKLW Definition 6.7. Consequently it generates an irreducible conformal net by their Theorem 6.8. Thus in this setting the polynomial energy condition by itself is equivalent to strong locality.
\end{proposition}
\begin{proof}
Let $H=L_0$ and $\mathcal D$ be its smooth domain. Inserting an output power $l$ in \eqref{eq:energyvoa5} costs at most $(1+|m|)^l$ and an extra input power $l$, by the energy shift. Thus the mode sum is continuous on $\mathcal D$ and closing from $V$ or from $\mathcal D$ gives the same operator by spectral truncation. The invariant unitary form gives local formal adjoints. Explicitly decompose into derivatives of quasi-primaries using $L_1=L_{-1}^*$ on grades. On a quasi-primary of integral weight $d$ the formal adjoint of $a[m]$ is $((-1)^d\theta a)[-m]$ with $\theta$ the unitary structure's antilinear involution. A derivative multiplies the shifted mode by a polynomial, hence acts on tests by a differential operator preserving supports.

The algebraic locality polynomials imply commutation on $\mathcal D$ for disjoint supports as in CKLW Appendix A. Directly the polynomial mode estimates on two successive factors make the matrix elements distributions on the product of two circles. Multiplication of the commutator by a power of $z-w$ gives zero by the formal identities, initially on finite-energy vectors and then by continuity. Such distributions are supported on the diagonal. The adjoint test obeys the same conclusion. Disjoint compact supports have a positive angular margin. Conjugation by $e^{itL_0}$ rotates one test and preserves disjointness for all small $|t|$. Proposition~\ref{arg9} proves commutation of the two generated von Neumann algebras. This gives locality of the interval assignment as required.\end{proof}

No optimal exponent for primary fields is needed. The converse in the last assertion is definitional for CKLW strong locality. In the terminology of Henriques and Tener~\cite{ht5}, it is the implication from polynomial energy bounds to AQFT-locality that requires the domain argument above.

\hd{A positive crossed series on an arbitrary energy band}
\label{sec:channel5}

We now seek the energy bounds without imposing a generation hypothesis. Work in the vacuum representation of a simple unitary VOA of CFT type, in the conventions of Section~\ref{sec:chiral5}. In particular $V=\bigoplus_{h\in\mathbb N_0}V_h$ has finite grades, $V_0=\mathbb C\Omega$, the grading is $H=L_0$, and $L_j^*=L_{-j}$. Write $E_h$ for grade projections, $P_N=\sum_{h\le N}E_h$, $\theta$ for the antiunitary involution and $\mathcal R=(-1)^H\theta$. Use
\[
       0<r<1,\qquad x=1-r^2,\qquad q=\frac{1-r}{1+r}
          =\frac{x}{(1+r)^2},\qquad
       D_r=x^H e^{-r L_1}.
\]
The band will be fixed while performing each differentiation. The estimate will be uniform in its size. Define
\begin{equation}
  F_r(v,b)=Y(D_r v,r)b,\qquad
  M_N(r)=\max_{\substack{v,b\in P_N V\\\|v\|=\|b\|=1}}
                      \|F_r(v,b)\| .
  \label{eq:matched5}
\end{equation}
For each finite pair this vector and all its derivatives exist in the smooth energy domain. Indeed for fixed homogeneous inputs, the squared norms of the output grades, times their radial powers, sum to a rational four-point function at separated radii. Equivalently for fixed $u,b$ of definite weights the norms $\|u[-l]b\|$ for large positive $l$ grow at most polynomially in $l$. Decompose $u$ into derivatives of Hermitian quasi-primaries as in Proposition~\ref{arg13}. For such a quasi-primary the lowering mode kills $b$ for $l$ large and the commutator of opposite modes is a fixed finite sum of zero modes with polynomial coefficients. This proof uses no uniform estimate in the input grade. The matrix $e^{-r L_1}$ on $P_N V$ is a finite polynomial. Thus the maximum exists and is finite. It is at least one by taking both inputs to be the vacuum.

For $v\in V$ define $C_k(v)\in V_k$ by the identities
\begin{equation}
     \langle u,C_k(v)\rangle
       =\langle v,Y((-2)^H e^{L_1}\theta u,-1)v\rangle ,
                  \qquad u\in V_k .
     \label{eq:channelcoeff5}
\end{equation}
Here and below a matrix element of $Y$ at a nonzero real point between finite vectors is a finite sum. The expression is antilinear in $u$ and $C_0(v)=\|v\|^2\Omega$. Reality of the vertex operations with respect to $\theta$ and rotation by $\pi$ give
\begin{equation}
        \langle C_k(\mathcal R b),u\rangle
           =\langle b,Y(2^H e^{L_1}u,1)b\rangle .
           \label{eq:channeldual5}
\end{equation}

Indeed, writing $P=(-1)^H$, conjugation by $P$ gives $P Y(w,-1)P=Y(Pw,1)$. Take the complex conjugate of \eqref{eq:channelcoeff5} with $v=P\theta b$ and use $\theta L_1=L_1\theta$ and $P(-2)^H=2^H$. This is a calculation of finite matrix elements throughout.

\Needspace{9\baselineskip}\pdfbookmark[2]{The crossed series}{proof23}
\begin{lemma}[the crossed series]\label{arg23}
For all finite $v,b$,
\begin{equation}
   \|F_r(v,b)\|^2
       =\sum_{k=0}^{\infty} q^k
               \langle C_k(\mathcal R b),C_k(v)\rangle .
       \label{eq:channel5}
\end{equation}
The series converges absolutely, locally with all derivatives in $0<q<1$. Consequently
\begin{equation}
   M_N(r)^2
     =\max_{\substack{v\in P_NV\\\|v\|=1}}
           \sum_{k\ge0}q^k\|C_k(v)\|^2.
           \label{eq:diagonal5}
\end{equation}
A maximizing pair may always be taken to have $b=\mathcal R v$. This is a statement about arbitrary superpositions in the band.
\end{lemma}
\begin{proof}
Here are the coordinate details for descendants. With a real fractional linear local coordinate $h(t)=z+a t/(1-c_0t)$, $a\ne0$, denote an insertion by
\[
             I_h(u)=Y(a^H e^{c_0L_1}u,z).
\]
An insertion at infinity with $J(t)=1/t$ and state $\theta b$ means the bra $\langle b|$. The invariant form gives $I_h(u)^*=I_{J\circ h}(\theta u)$ as a reflected insertion. For $h(t)=z+t$ this is exactly $Y(e^{zL_1}(-z^{-2})^H\theta u,z^{-1})$, since $e^{zL_1}(-z^{-2})^H=(-z^{-2})^H e^{-L_1/z}$. The general formula follows by composing the origin-fixing coordinates. In particular the order of the two factors in $D_r$ matters.

We use only genus-zero rational covariance. To recall its algebraic basis, the commutators with $L_{-1},H,L_1$ give respectively translation, dilation, and for the last generator
\[
       [L_1,Y(u,z)]
        =z^2\partial_z Y(u,z)+2zY(Hu,z)+Y(L_1u,z).
\]
Integrating the latter formal identity gives the coordinate $z\mapsto z/(1-sz)$ and local matrix $(1-sz)^{-2H}\exp[(s/(1-sz))L_1]$. The matrix for two origin-fixing coordinates composes because $[H,L_1]=-L_1$. Vacuum invariance thus gives simultaneous fractional linear covariance with the indicated local coordinates, first as series and then as rational identities. The limiting convention at infinity follows from the reflected insertion or the invariant pairing. Integral grades and bosonic locality make permutations rational identities without branch choices. No unitary implementing a non-real time evolution on the Hilbert space is required.

Put $\phi(t)=(r+t)/(1+rt)$, $m(t)=(t-1)/(t+1)$, and let $I(t)=t$. Before the change of coordinate the four insertions in the squared norm have coordinates and labels
\[
       (J,\theta b),\qquad (I,b),\qquad
       (\phi\circ J,\theta v),\qquad (\phi,v).
\]
Indeed $J\circ\phi=\phi\circ J$ and $I_\phi(v)=Y(D_rv,r)$. Apply $m$ simultaneously. The elementary identities
\[
        m\circ J=-m,\qquad m\circ\phi=q\,m
\]
give the pair with labels $\theta b,b$ at $1,-1$ and the pair with labels $\theta v,v$ at $q,-q$, each with its transformed coordinate. Radial expansion through the intervening annulus inserts the grade projections with factors $q^k$. For the inner pair before scaling, its grade-$k$ coefficient paired with $u$ is the three-point function with additional insertion $(J,\theta u)$. Undoing $m$ puts that insertion at
\[
      (m^{-1}\circ J)(t)=-\frac{1+t}{1-t}
                              =-1-\frac{2t}{1-t}.
\]
This is \eqref{eq:channelcoeff5}. For the outer pair evaluated on $u$ the corresponding coordinate is $m^{-1}(t)=1+2t/(1-t)$, giving \eqref{eq:channeldual5}. This proves the coefficient formula.

More explicitly, the grade expansion can be made by first placing the two points within each pair at unequal radii and expanding in the overall scale of the inner pair. For a fixed coefficient only its grade is inserted. In fact, on components of weights $i,j$ the two local dilations contribute $q^{i+j}$ and projection of the product onto $V_k$ contributes $q^{k-i-j}$ by dilation covariance. Thus the power is $k$ even for superpositions, by expanding each transformed input into its finitely many homogeneous components. Each resulting three-point function is rational in the positions, with coinciding points excluded. Continue the coefficients to the displayed distinct equal-radius positions. In the four-point rational function the only possible poles in the scale variable away from zero and infinity are now at $q=\pm1$. There are no negative powers by the nonnegative grading of the inner pair, including its two local scale factors. Hence this Taylor series and its derivatives converge absolutely on compact subsets of $|q|<1$. Finally Cauchy--Schwarz bounds the sum by the geometric mean of the diagonal sums for $\mathcal R b$ and $v$. The involution $\mathcal R$ preserves the band, so $b=\mathcal R v$ attains equality for each $v$. This gives \eqref{eq:diagonal5}.\end{proof}

No identification of the coefficients in \eqref{eq:channelcoeff5} with a primary basis has been used. Dropping either local-coordinate exponential would in general be incorrect. The appeal of \eqref{eq:diagonal5} is that it tests all finite-band matrix elements in \eqref{eq:channeldual5} and admits an energy estimate by differentiating a single four-point norm.

\Needspace{18\baselineskip}\head{A check with two input grades.}
In the vacuum Heisenberg algebra take $[J_m,J_n]=m\delta_{m+n,0}$, $J_n^*=J_{-n}$, $a=J_{-1}\Omega$ and $J(r)=Y(a,r)$. Then $\theta a=-a$, $L_1a=0$ and $\mathcal R a=a$. For $v=(\Omega+i a)/\sqrt{2}$ the matching input is $b=(\Omega-i a)/\sqrt{2}$. Thus
\[
 2F_r(v,b)=\Omega+xJ(r)a+i\big(xJ(r)\Omega-a\big).
\]
The two terms have opposite oscillator parity. The commutator gives $\|J(r)\Omega\|^2=x^{-2}$ and $\|J(r)a\|^2=r^{-4}+x^{-2}+1$, where the extra unit comes from the second copy of $J_{-1}$ in $J_{-1}a$. Using $\langle\Omega,J(r)a\rangle=r^{-2}$ and $\langle a,J(r)\Omega\rangle=1$ yields
\[
 \|F_r(v,b)\|^2
   =1+\tfrac14 x^2(1+r^{-2})^2
   =1+\frac{16q^2(1+q^2)^2}{(1-q^2)^4}.
\]
By \eqref{eq:channel5}, $C_1(v)=0$ and $\|C_2(v)\|^2=16$. The choice of the second input matters at grade two. Taking $b=v$ instead gives $\|F_r(v,v)\|^2=1+x^2(1-r^{-2})^2/4=1+O(q^4)$. No maximizing property of this pair is assumed.

\hd{A Virasoro inequality with a narrow zero}
\label{sec:notch5}

We need an energy inequality whose error is linear in the largest Fourier index. The single-mode bound with a quadratic central term is insufficient. The general inequality used below is in the family of conformal quantum energy inequalities of Fewster and Hollands \cite{fh5}. We give the argument in the present normalization to avoid assuming any prior locality theorem for the VOA.

\Needspace{9\baselineskip}\pdfbookmark[2]{A weighted energy inequality}{proof24}
\begin{lemma}[a weighted energy inequality]\label{arg24}
For integers $m\ge2$ set
\[
      a_n=\frac{2(m-n)}{m(m-1)}\quad (1\le n<m),
      \qquad \sum_n a_n=1,\qquad
      A=\sum_n n a_n=\frac{m+1}{3}.
\]
There is a finite constant $C_c$ depending only on the central charge such that for every energy-smooth $\psi$
\begin{equation}
       \sum_{n=1}^{m-1}a_n\,\operatorname{Re}\langle\psi,L_n\psi\rangle
             \le \langle\psi,H\psi\rangle+C_c m\|\psi\|^2 .
        \label{eq:notch5}
\end{equation}
\end{lemma}
\begin{proof}
Use normalized circle integral $\int f=\int_0^{2\pi} f(\vartheta)d\vartheta/(2\pi)$, $T(e^{in\vartheta})=L_n$ and $\mathcal T(f)=T(f)-(c/24)\int f$. The commutators are
\begin{equation}
      i[\mathcal T(X),\mathcal T(g)]
        =\mathcal T(X'g-Xg')-\frac{c}{12}\int X'''g .
      \label{eq:virshift5}
\end{equation}
For a strictly positive smooth real $f$, write $\kappa=(\int f^{-1})^{-1}$ and take a smooth lift $\rho$ of a circle diffeomorphism with $\rho'=\kappa/f$. The usual straightening argument gives
\begin{equation}
       T(f)\ \ge\
        \frac{c}{24}\left(\int f-\kappa-\int\frac{f'^2}{f}\right)
        \ \ge\ -\frac{c}{24}\int\frac{f'^2}{f} .
       \label{eq:qei5}
\end{equation}
Here is a derivation on the algebraic representation. For $n>0$ the commutator $[L_n,L_{-n}]=2nH+(c/12)(n^3-n)$ and adjunction give, by descent in steps of $n$, on grade $h$
\[
     \|L_{\pm n}E_h\|\le C_c(1+n)^2(1+h).
\]
For $1\le n\le N$ we will also use $\|L_nP_N\|\le C_c(1+N)^2$, since the squared norms sum at most $1+N/n$ increments each bounded by $2nN+c n^3/12$. A positive mode with $n>N$ kills this band. Orthogonality of output grades is used in passing to the band. The first, rougher bound gives $\|(1+H)^p\mathcal T(g)u\|\le C_{p,g}\|(1+H)^{p+1}u\|$ by Fourier summation. Also
\[
       \|[(1+H)^p,\mathcal T(g)]u\|
           \le C_{p,g}\|(1+H)^p u\|
\]
for nonnegative integral $p$, using the difference of the two powers on a single grade. The constants can be taken uniform along a smooth compact path of test functions. These estimates justify \eqref{eq:virshift5} on the smooth domain.

Interpolate $\rho_s=(1-s)\mathrm{id}+s\rho$ for $0\le s\le1$, put $X_s=\dot\rho_s\circ\rho_s^{-1}$ and $g_s=(\rho_s'f)\circ\rho_s^{-1}$. Then $\dot g_s=X_s'g_s-X_sg_s'$, $g_0=f$, $g_1=\kappa$. For an initially finite unit vector take a cutoff $P_J$ containing it and solve the finite-dimensional equation
\[
     \dot v_J=iP_J\mathcal T(X_s)P_J v_J.
\]
The norm is conserved. All norms $\|(1+H)^p v_J\|$ stay bounded independently of $J$ along this path by the commutator bound and the differential inequality for the squared norm. Differentiate the expectation of $\mathcal T(g_s)$. Replacing $P_J\mathcal T(X_s)v_J$ by $\mathcal T(X_s)v_J$ incurs an error tending uniformly to zero, since the omitted tail has norm $O((1+J)^{-1})$ by the order-two bound on $v_J$, and $\|\mathcal T(g_s)v_J\|$ stays bounded. Equation \eqref{eq:virshift5} then gives
\[
      \frac{d}{ds}\langle v_J,\mathcal T(g_s)v_J\rangle
             =\frac{c}{12}\int X_s'''g_s+o(1).
\]
By the chain rule for the Schwarzian $S\rho=\rho'''/\rho'-(3/2)(\rho''/\rho')^2$, $\partial_s S\rho_s=(X_s'''\circ\rho_s)(\rho_s')^2$. The integrated term therefore equals $(c/12)\int f S\rho=(c/24)\int f'^2/f$. Use $H\ge0$ at the final endpoint, take $J$ to infinity, and extend from finite to smooth vectors. This proves \eqref{eq:qei5}, including the sign of the central term, without convergence of the evolved vectors being needed.

For $f_m=1-\sum_{n=1}^{m-1}a_n\cos(n\vartheta)$ one has
\[
       f_m=\frac{m}{m-1}
        \left(1-\left|\frac{1}{m}\sum_{j=0}^{m-1} e^{ij\vartheta}\right|^2\right).
\]
On $|\vartheta|\le 2\pi/m$, Cauchy--Schwarz and $\sin^2 u\le2(1-\cos u)$ give $|f_m'|^2\le 2m^2 f_m$. On the remainder of $[-\pi,\pi]$ the geometric sum divided by $m$ has modulus at most $\pi/(m|\vartheta|)\le1/2$. Thus $f_m\ge3/4$ there. Parseval gives $\int |f_m'|^2=\tfrac12\sum a_n^2 n^2\le C m$. Consequently $\int |f_m'|^2/(f_m+\epsilon)\le C m$ uniformly for $\epsilon>0$. Apply \eqref{eq:qei5} to $f_m+\epsilon$ and let $\epsilon$ decrease to zero. This proves \eqref{eq:notch5}.\end{proof}

The order of this bound is important. Applying the single-mode estimate to each term separately would allow an error of order $m^2$. The derivative used in the next section divides this error by an order-$m$ quantity.

\Needspace{16\baselineskip}\hd{Uniform control of the crossed energy}
\label{sec:crossing5}

\Needspace{9\baselineskip}\pdfbookmark[2]{A fixed fraction in finitely many crossed grades}{proof25}
\begin{proposition}[a fixed fraction in finitely many crossed grades]\label{arg25}
There is an integer $K_*$ depending only on the central charge such that for every integer $N\ge1$, with
\begin{equation}
       m=(N+1)^4,\qquad x=m^{-4},\qquad
       r=\sqrt{1-x},\qquad q=\frac{x}{(1+r)^2},
       \label{eq:choice5}
\end{equation}
each maximizer $v$ of \eqref{eq:diagonal5} satisfies
\begin{equation}
        \sum_{k\le K_*} q^k\|C_k(v)\|^2\ge \tfrac12 M_N(r)^2 .
        \label{eq:lowmass5}
\end{equation}
Neither the dimensions of the energy spaces nor any structure constants enter $K_*$.
\end{proposition}
\begin{proof}
Take $b=\mathcal R v$ and write $\psi=F_r(v,b)$, $M=\|\psi\|=M_N(r)$. In all differentiations keep these two inputs fixed at their maximizing values at the chosen $r$. In particular we never differentiate a maximum. For any $w,z\in P_N V$,
\begin{equation}
     \|F_r(w,z)\|\le M\|w\|\,\|z\|.
     \label{eq:bilin5}
\end{equation}
For convenience write $\ell(U)=\operatorname{Re}\langle\psi,U\rangle/M^2$ and put
\[
     E=\ell(H\psi),\qquad
     D=\ell(F_r((H+rL_1)v,b)),\qquad
     B=\ell(F_r(v,Hb)),\qquad
     J_1=\ell(F_r(L_1v,b)).
\]
We have $|D|+|B|+|J_1|\le C_c (N+1)^2$ by \eqref{eq:bilin5} and the Virasoro bound in Lemma~\ref{arg24}.

First calculate the logarithmic derivative using $x=1-r^2$ as variable. The identities
\[
        D_r^{-1}H D_r=H+rL_1,\qquad
        x\partial_x D_r=H D_r+\frac{x}{2r}D_r L_1
\]
and $r\partial_r Y(u,r)=[H,Y(u,r)]-Y(Hu,r)$ for fixed $u$ give
\begin{equation}
        \frac{x}{2}\partial_x\log \|\psi\|^2
              =D+\frac{x}{2r}J_1-\frac{x}{2r^2}(E-D-B).
       \label{eq:derchannel5}
\end{equation}
Only the last term requires information on the output energy. To get it, for $1\le n<m$ use the exact mode identity
\begin{align}
 L_n\psi={}&r^n\big[H\psi+n F_r((H+rL_1)v,b)-F_r(v,Hb)\big]
                  +F_r(v,L_n b)\notag\\
            &+\sum_{j=1}^{n}\binom{n+1}{j+1}r^{n-j}
                         F_r(U_j v,b),\qquad
                 U_j=D_r^{-1}L_jD_r .
        \label{eq:ward5}
\end{align}
Indeed in the Virasoro commutator the $L_{-1}$ term differentiates the insertion point, the $L_0$ term has coefficient $(n+1)r^n$, and the remaining terms are displayed in the sum. All the new inputs are in the original band. On that band
\begin{equation}
     U_j=x^j e^{rL_1}L_j e^{-rL_1}
       =x^j\sum_{i=0}^{N-j}(-r)^i\binom{j+i-2}{i}L_{j+i}
         \quad(j\ge2),\qquad U_1=xL_1 .
     \label{eq:lowering5}
\end{equation}
The empty sum is zero. This uses $[L_1,L_j]=(1-j)L_{j+1}$ and involves no norm bound for the two exponentials separately.

Write $P=N+1$. By Lemma~\ref{arg24}, for $j\ge1$ we have
\[
           \|U_j P_N\|\le C_c P^2(xP)^j .
\]
For $j\ge2$ use $\sum_{i=0}^{N-j}\binom{j+i-2}{i}=\binom{N-1}{j-1}\le P^{j-1}$ if $j\le N$. Therefore, uniformly for $1\le n<m$, the last sum in \eqref{eq:ward5} has norm bounded by
\[
      C_c M P^2 m \sum_{j\ge1}(m x P)^j
                  \le 2 C_c M m^2 x P^3 .
\]
Here $m x P\le1/2$. The other terms involving $Hb$ and $L_n b$ cost at most $C_c M P^2$ even when $n>N$, since then $L_n b=0$. Define
\[
       \delta=\sum_n a_n(1-r^n),\qquad
       A_r=\sum_n a_n n r^n,\qquad A=\sum_n a_n n.
\]
Apply $\ell$ and average \eqref{eq:ward5} with the coefficients of Lemma~\ref{arg24}. Combining with \eqref{eq:notch5} gives
\begin{equation}
       \delta E\ \ge\ A_r D-C_c(m+P^2+m^2 xP^3).
       \label{eq:erlower5}
\end{equation}
Constants denoted by $C_c$ may increase but are independent of $N$ and the maximizer.

The necessary cancellation is quantitative. With $u=1-r=x/(1+r)$,
\[
   u A r^{m-1}\le\delta\le u A,\qquad
   A r^{m-1}\le A_r\le A,\qquad r^{m-1}\ge 1-mx .
\]
It follows that
\begin{equation}
    \frac{x}{2r^2\delta}\le\frac{C}{m},\qquad
    \left|1-\frac{x A_r}{2r^2\delta}\right|\le C m x .
    \label{eq:cancel5}
\end{equation}
In the second comparison the factor outside the two ratios near one is $(1+r)/(2r^2)=1+O(x)$. Insert \eqref{eq:erlower5} in \eqref{eq:derchannel5} and use absolute values on all signed terms including $D$. Then
\[
   \frac{x}{2}\partial_x\log\|\psi\|^2
     \le C_c\left(m x P^2+xP^2+1+P^2/m+m xP^3\right)\le C_c'.
\]
All error terms here are evaluated at \eqref{eq:choice5}. The bound holds regardless of the size of $M$.

Finally $x\partial_x\log q=1/r$. The derivative on the left is precisely $1/(2r)$ times the mean grade in the positive series \eqref{eq:diagonal5} for the fixed maximizing input. The mean is bounded by $2C_c'$. Taking $K_*=\lceil4C_c'\rceil$ and bounding the probability of grades above $K_*$ proves \eqref{eq:lowmass5}.\end{proof}

\hd{Closing the estimate at the same cutoff}
\label{sec:complete5}

\Needspace{6\baselineskip}\begin{proof}[Proof of Theorem~\ref{main}]
We work first with the nonnegative integral CFT grading used in Lemma~\ref{arg23}. The simple unitary case has this grading. Indeed a vector at the lowest grade is killed by $L_1$ and $[L_1,L_{-1}]=2H$ implies that grade is nonnegative. A vector at grade zero is also killed by $L_{-1}$, so its vertex operator is constant and commutes with every mode by locality. This constant acts as a scalar by simplicity, for instance by taking an eigenvector on the finite-dimensional zero grade and using invariance of its eigenspace. The creation property identifies the vector as a scalar multiple of the vacuum.

Fix $N$ and use the parameters of \eqref{eq:choice5}. Write $M=M_N(r)\ge1$. By \eqref{eq:diagonal5} each $C_j(w)$ for $\|w\|=1$ in the band has norm at most $q^{-j/2}M$. For each fixed homogeneous $u$ of grade $h$ we can write $u=2^H e^{L_1}z$ with $z=e^{-L_1}2^{-H}u$ in grades $0$ through $h$. Applying \eqref{eq:channeldual5} to $E_j z$ gives
\[
          |\langle b,Y(u,1)b\rangle|\le C_u q^{-h/2}M\|b\|^2 ,
                            \qquad b\in P_N V .
\]
Polarize this finite-band form and take its blocks between grades whose difference selects the desired mode. The input grades for one mode have orthogonal outputs. As $q^{-1}\le4(N+1)^{16}$, this proves for every fixed $u$
\begin{equation}
        \|P_N u[l]P_N\|\le C_u (N+1)^{p_u} M
                 \qquad(l\in\mathbb Z).
        \label{eq:linearM5}
\end{equation}
We next improve the power of $M$ for each fixed $u$ to $1/2$. No claim of uniformity over unbounded $h$ will be needed.

Take a Hermitian quasi-primary $a$ of positive integral weight $d$. For $1\le l\le N$, the commutator
\[
      [a[l],a[-l]]=\sum_{j=0}^{2d-1}\binom{l+d-1}{j}
                                     (a_{(j)}a)[0]
\]
uses a fixed finite list. Thus \eqref{eq:linearM5} bounds its compression by $C_a (N+1)^{p_a} M$. We spell out the descent of \cite[Prop.~3.3]{ctw5} in the input-cutoff form of \cite[Eq.~(3.11)]{oai5}. Put $B_s=\|a[-l]E_s\|$ for fixed $l$, with $B_s=0$ on missing grades. Since $\|a[l]E_s\|=B_{s-l}$, adjunction gives
\[
 B_s^2\le B_{s-l}^2+\|E_s[a[l],a[-l]]E_s\|
       \le B_{s-l}^2+C_a(N+1)^{p_a}M,\qquad 0\le s\le N.
\]
After at most $1+\lfloor s/l\rfloor$ steps the remaining input grade is negative. Orthogonality of the output grades gives
\[
      \|a[-l]P_N\|\le C_a' (N+1)^{p'_a}\sqrt M .
\]
This is the uncompressed output, including the last raising step. Compress the other sign by adjunction. For the zero mode use $d\,a[0]=[L_1,a[-1]]$ and the known polynomial bound on $L_1P_{N+1}$. In $L_1a[-1]P_N$ only $L_1$ needs the enlarged cutoff. In $a[-1]L_1P_N$ the input to $a[-1]$ is already below grade $N$. The vacuum is immediate. Decomposition into derivatives of Hermitian quasi-primaries, and $|l|\le N$ for nonzero compressed modes, now show
\begin{equation}
        \|P_N u[l]P_N\|\le C'_u (N+1)^{p'_u}\sqrt M
               \qquad(l\in\mathbb Z)
        \label{eq:sqrtM5}
\end{equation}
for each fixed homogeneous $u$.

Choose once and for all bases of $V_k$ for $0\le k\le K_*$. These are finitely many vectors in total. For each basis vector the field in \eqref{eq:channelcoeff5} is a fixed sum of homogeneous fields. There are at most $2N+1$ contributing mode numbers for each between band vectors. Consequently \eqref{eq:sqrtM5} yields, for every unit $v$ in this band,
\[
          \sum_{k\le K_*}\|C_k(v)\|^2
                    \le C (N+1)^p M .
\]
Use a maximizing $v$ in \eqref{eq:lowmass5} and $q\le1$ to get $M^2/2\le C (N+1)^p M$. Divide by $M$ at this same cutoff. Inserting the resulting polynomial bound in \eqref{eq:linearM5} proves polynomial compression estimates for all fixed fields. Taking $N=1+s+|l|$ includes the entire output of $u[l]$ from grade $s$. Summing squares over grades proves \eqref{eq:energyvoa5}.

Proposition~\ref{arg13} now gives strong locality and the conformal net conclusion. No bound on a character, finite strong generation hypothesis, initial rate of energy growth, assumption of integrability or existing operator-algebraic net has been used.\end{proof}

The number of low grades needed in Proposition~\ref{arg25} may depend on the central charge. The constants in Theorem~\ref{main} can depend on the VOA and the field. The argument does not bound arbitrary intertwining operators, prove rationality or identify all representations of the resulting net. It treats a single vacuum VOA. A claim concerning a different Hilbert representation would need its own control of the matrix elements in \eqref{eq:channeldual5}.

\Needspace{25\baselineskip}
\head{Correspondence.}
I welcome correspondence on any aspect of the proof, particularly the passage to strong commutation in Proposition~\ref{arg9} and the uniform grade bound in Proposition~\ref{arg25}. I would be pleased to discuss the argument in a mutually convenient format.

\head{Author contribution and AI use.}
Bodi Shaibat directed the research and selected the result. OpenAI Codex developed the time-averaged inverse, the crossed expansion, the Virasoro inequality and the cutoff argument. ChatGPT assembled the vacuum argument, wrote the introduction, added the Heisenberg example and edited the presentation. Independent verification remains outstanding.

\Needspace{12\baselineskip}
\phantomsection

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{9}
\setlength{\itemsep}{3pt plus 1pt minus 1pt}
\bibitem{cklw5} S. Carpi, Y. Kawahigashi, R. Longo and M. Weiner. \emph{From vertex operator algebras to conformal nets and back}. \pub{10.1090/memo/1213}{Mem. Amer. Math. Soc. \textbf{254} (2018), no.~1213}. \arxiv{1503.01260}.
\bibitem{ctw5} S. Carpi, Y. Tanimoto and M. Weiner. \emph{Local energy bounds and strong locality in chiral CFT}. \pub{10.1007/s00220-021-04291-9}{Commun. Math. Phys. \textbf{390} (2022), 169--192}. \arxiv{2103.16475}.
\bibitem{ct5} S. Carpi and L. Tomassini. \emph{Energy bounds for vertex operator algebra extensions}. \pub{10.1007/s11005-023-01682-y}{Lett. Math. Phys. \textbf{113} (2023), article~59}. \arxiv{2303.14097}.
\bibitem{fh5} C. J. Fewster and S. Hollands. \emph{Quantum energy inequalities in two-dimensional conformal field theory}. \pub{10.1142/S0129055X05002406}{Rev. Math. Phys. \textbf{17} (2005), 577--612}. \arxiv{math-ph/0412028}.
\bibitem{ht5} A. G. Henriques and J. E. Tener. \emph{Integrable VOAs}. Preprint (2026). \arxiv{2612.14770}.
\bibitem{oai5} OpenAI. \href{https://github.com/openai/math/tree/main/preprints/Strongly-rational-unitary-vertex-operator-algebras-and-conformal-nets-September-25-2026}{\emph{Strongly rational unitary vertex operator algebras and conformal nets}}. Preprint, 25 September 2026.
\end{thebibliography}
\end{document}